\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor,hyperref}
\definecolor{ink}{HTML}{153553}
\definecolor{sea}{HTML}{006458}
\hypersetup{colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdftitle={Counterexamples to two conjectures on quadratic norm counts},pdfauthor={Daniel Cahill}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\N}{\mathrm N}
\newcommand{\A}{A_{p,m}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Counterexamples to two conjectures\\[4pt] on quadratic norm counts}\par\medskip
{\large Daniel Cahill}\par
\end{center}
\begin{abstract}
For the number of signed integral representations of $m^n$ by $x^2+py^2$,
we disprove John C's proposed product formula and both implications of the
proposed test for nonpolynomiality. The two failures of the test come from
different phenomena. Two nonprincipal classes of order two cancel, while the
gcd of the exponents of nonreal representations can lose an odd class order.
We give explicit counts and elementary descent proofs for the two infinite
sequences needed for the test.
\end{abstract}
\section{The questions and the answer}
Fix an odd prime $p$ and a positive integer $m$ represented by $x^2+py^2$.
Write
\[
 \A(n)=\#\{(x,y)\in\Z^2:x^2+py^2=m^n\},\qquad
 S=\{q\mid m:q\text{ odd prime},\ q\ne p,\ (\tfrac{-p}{q})=1\}.
\]
Set $\sigma=\sum_{q\in S}v_q(m)$ and
\[
g_p(s)=\gcd\{k\ge1:\exists x,y\in\Z,\ y\ne0,\ x^2+py^2=s^k\}.
\]
The condition $y\ne0$ applies only in the gcd. Scaling both entries is allowed.

Conjecture A of \cite{john} includes the case $p=3$, $m$ even, $\sigma>1$.
If the Jacobi symbol of $-3$ modulo the part of $m$ prime to $6$ is $1$,
the proposed count in this case is $2\prod_{q\in S}(1+nv_q(m))$.
Conjecture B asserts that $\A$ fails to agree with a polynomial precisely when
\begin{equation}\label{test}
(p\ne7,\ p\equiv7\pmod8,\ 2\mid m)
\quad\text{or}\quad
(\sigma>1,\ \exists s\in S:\ g_p(s)\nmid v_s(m)).
\end{equation}
We use the displayed equivalence in the question on its stated domain.

\begin{theorem}\label{main}
Conjecture A fails at $(p,m,n)=(3,196,1)$. For every integer $n\ge0$,
\[
 A_{5,21}(n)=2(n+1)^2,\qquad
 A_{23,6561}(n)=4\lfloor4n/3\rfloor+2.
\]
Condition \eqref{test} holds in the first sequence and fails in the second.
Thus neither implication of B holds, whether the exponent starts at one or zero.
\end{theorem}

\noindent
The contribution here is the application to the revised assertions. The
classical representation formula in \cite[eq.~(1)]{hirsch} covers the first
form. Krause \cite{krause} already gave the ideal-counting reduction for
$p\equiv1\pmod4$ and odd $m$ coprime to $p$, which includes $(5,21)$.
\newpage
\section{The product formula}
We have $196=13^2+3\cdot3^2=2^2 7^2$, with $-3\equiv 2^2\pmod7$.
Thus $S=\{7\}$, $\sigma=2$ and the Jacobi symbol modulo $49$ is one.
The prediction at $n=1$ is six. Since $|y|\le8$, all possibilities are visible in
\[
\begin{array}{c|rrrrrrrrr}
 |y|&0&1&2&3&4&5&6&7&8\\ \hline
 196-3y^2&196&193&184&169&148&121&88&49&4
\end{array}
\]
There are two solutions at zero and four at each of $|y|=3,5,7,8$, giving
eighteen. Indeed, the classical formula gives $6(2n+1)$ for $n\ge1$.
To see this directly from \cite{hirsch}, count divisors $2^i7^j$ with
$0\le i,j\le2n$. The difference of counts in classes $1,2$ modulo $3$ is
$2n+1$, by summing $(-1)^i$. The difference in classes $4,8$ modulo $12$
is also $2n+1$, by restricting to $i\ge2$. The coefficients in that formula
are two and four respectively.

\section{When the test holds but the count is polynomial}
Put $w=\sqrt{-5}$, so $\N(x+yw)=x^2+5y^2$. Both $3$ and $7$ split since
$-5$ has roots $\pm1$ and $\pm3$ respectively, and $21=1^2+5\cdot2^2$.
Modulo five, neither three nor seven is a square. Thus a representation of
either prime to the power $k$ forces $k$ even. The norms of $2+w$ and
$2+3w$ are $9$ and $49$, proving $g_5(3)=g_5(7)=2$.
Both valuations are one and $\sigma=2$, proving \eqref{test}.

In ideal language the two primes above three and seven dividing $1+2w$
have inverse classes. Each class is nontrivial since there are no elements of
norm three or seven. Each square is principal by the witnesses just given or
their conjugates, which are nonzero at one root of the corresponding prime.
Hence the classes coincide and every choice of exponents above $3^n7^n$
is principal in Krause's count. The following direct proof also gives a
canonical parametrisation without any class group computation.

\begin{lemma}
Every element of norm $21^n$ in $\Z[w]$ is uniquely a sign times a product
of $n$ entries from the following array, with multiplicities $(a,b,c,d)$
in row order and $\min(b,c)=0$:
\[
\begin{array}{c|cc}
 & w\mapsto3\pmod7 & w\mapsto-3\pmod7\\ \hline
 w\mapsto1\pmod3 & 1+2w & 4-w\\
 w\mapsto-1\pmod3 & 4+w & 1-2w
\end{array}
\]
\end{lemma}
\begin{proof}
Each entry has norm $21$ and vanishes at exactly its indicated row and
column evaluations. For $n>0$, an element $z$ of norm $21^n$ vanishes at
some row and some column, as the product of the evaluations in each pair
is the reduced norm. For the entry $u$ at their intersection, $z\bar u$
vanishes at both roots for each prime. Subtraction and addition show that
both coefficients are divisible by both primes. Hence $z/u=z\bar u/21$
is integral in $\Z[w]$, and has norm $21^{n-1}$. The only elements of norm
one are $\pm1$.

The products on the two diagonals both equal $21$. Exchanging off-diagonal pairs
for diagonal pairs achieves $\min(b,c)=0$. For uniqueness cancel common
entries from two equal signed products. The remaining arrays occupy exactly
the same rows and columns, detected by vanishing at the four evaluations.
Their supports are disjoint. A single occupied row or column would force a
common entry. With both rows and columns occupied each support needs at
least two cells. Disjointness forces the two opposite diagonals, one of
which is forbidden. Thus both arrays are empty and the signs agree.
\end{proof}
The row and column sums $r=a+b$ and $s=a+c$ specify the array:
\[
 (a,b,c,d)=(\min(r,s),\ r-\min(r,s),\ s-\min(r,s),\ n-\max(r,s)).
\]
Every $0\le r,s\le n$ occurs, giving $2(n+1)^2$ signed products.

\section{When the test fails but the count is nonpolynomial}
Put $w=\sqrt{-23}$ and $m=3^8=6561=(-57)^2+23\cdot12^2$.
Here $S=\{3\}$ and $\sigma=8$. The norms of $2+w$ and $6+3w$ are
$3^3$ and $3^5$. Since $\gcd(3,5)=1$, we obtain $g_{23}(3)=1$.
Both clauses of \eqref{test} fail.

Set $\alpha=2+w$, $\beta=2-w$. We claim that all elements of $\Z[w]$
of norm $3^k$ are uniquely of the form
\[
 \pm 3^j\alpha^u\beta^v,\qquad
 2j+3u+3v=k,\qquad j,u,v\ge0,\qquad \min(u,v)=0.
\]
Indeed, below norm $27$ the powers $1,3,9$ give only $\pm1$, no elements,
and $\pm3$, respectively. For $k\ge3$ write $z=x+yw$. Then
$(x-2y)(x+2y)\equiv0\pmod{27}$. If $3\mid y$, then $3\mid x$ and
$z/3$ is integral. Otherwise only one factor is divisible by three, so
$x\equiv\pm2y\pmod{27}$. In the positive case
\[
 z\beta=(2x+23y)+(2y-x)w\in27\Z[w],
\]
giving $z/\alpha\in\Z[w]$. The negative case gives $z/\beta$ by conjugation.
Induction lowers $k$ by two or three. Replace each $\alpha\beta$ by $3^3$.
For uniqueness, the evaluations at $w=\pm1$ modulo three both vanish
on the product precisely when $j>0$. Strip off all such powers of three.
The remaining evaluations distinguish the two possible nonconstant powers
and the unit case, the norm determines the exponent, and the sign follows.

For $k=8n$ the nonzero exponent, if present, must equal $2i$ with
$1\le i\le\lfloor4n/3\rfloor$, giving $j=4n-3i$. Including the pure power
of three and both signs proves the formula in Theorem~\ref{main}. Any
polynomial agreeing at positive integers would coincide identically with
$16n/3+2$ by its values on all positive multiples of three. At one the
actual value is six. This completes the proof.\hfill$\square$

\newpage
\section{Why the gcd loses information}
For comparison with \cite{krause}, suppose $p\equiv1\pmod4$ and $s$ is an
odd split prime distinct from $p$. In the maximal order $\Z[\sqrt{-p}]$
write $(s)=P\bar P$ and let $t$ be the order of the class of $P$.
An element of norm $s^k$ generates $P^r\bar P^{k-r}$, so $t\mid2r-k$.
In particular even $t$ forces even $k$. A generator of $P^t$ cannot be real,
since a rational integer has equal valuations at the two primes. This generator
and its multiple by $s$ give exponents $t$ and $t+2$. Consequently
$g_p(s)=\gcd(t,2)$. This calculation concerns the maximal-order setting of
the earlier question. The preceding descent at $p=23$ works directly in
the order defining the original pairs.

\paragraph{Scope.}
The conclusions concern the literal statements in \cite{john}. In particular
the $p=5$ example uses B as written, without a supplementary exclusion of
all cases covered by A. The $p=23$ example also contradicts the intervening
polynomial prediction when $\sigma\ne1$ and all the indicated gcds divide the
valuations. No general classification is asserted.

\paragraph{Formal statements.}
In namespace \texttt{John029}, \texttt{A\_false} quantifies over every possible
class-number function because only the fifth case is needed. The proofs
\texttt{P5.exact\_count} and \texttt{P23.exact\_count} concern cardinalities
of the signed integer-pair subtypes for arbitrary natural exponents. The
theorem \texttt{both\_directions} treats both starting conventions for B
with real polynomial coefficients.

\paragraph{Verification and assistance.}
The companion Lean sources address the contradiction at $n=1$ for A,
the two all-exponent formulas for B, and the corresponding logical
implications. The historical divisor formula and ideal-class explanations
are mathematical context. Daniel Cahill directed the research. AI assistance
was substantial in developing and checking the arguments, preparing the
formalisation and drafting the text. Independent human peer review is
not claimed.

\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.
\end{document}